\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,xcolor,tikz,fancyhdr}
\usepackage[shortlabels]{enumitem}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142E47}
\definecolor{sea}{HTML}{006862}
\definecolor{slate}{HTML}{42586A}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,pdftitle={Sharp Interaction Thresholds for Local Certification of Hypergraph Cut Costs},pdfauthor={Vicent Ribas}}
\titleformat{\section}{\normalfont\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{8pt}{9pt}
\titlespacing*{\subsection}{0pt}{10pt}{5pt}
\setlist{nosep,leftmargin=1.6em}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\HC}{\operatorname{HC}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\BB}{\mathbb F_2}
\newcommand{\ind}{\mathbf 1}
\newcommand{\loc}{\beta_{\mathrm{loc},K}}
\newcommand{\rep}{\beta_{\mathrm{rep}}}

\newcommand{\sm}{\setminus}

\newcommand{\core}{\mathcal C}

\begin{document}
\thispagestyle{first}
{\sffamily\bfseries\color{sea}PREPRINT \quad / \quad VERSION 0.6.1 \quad / \quad 20 DECEMBER 2026}\par
\vspace{7pt}
{\LARGE\bfseries\color{ink}Sharp Interaction Thresholds for Local\\[3pt]Certification of Hypergraph Cut Costs\par}
\vspace{6pt}
{\large\sffamily\color{ink}Vicent Ribas}\par\vspace{2pt}
{\small\sffamily\color{slate}Eurecat Centre Tecnol\`ogic de Catalunya, Barcelona \enspace$\cdot$\enspace Scientific Coordinator}\par\vspace{2pt}
{\small\sffamily\color{slate}Supplement and all versions: \href{https://doi.org/10.5281/zenodo.25451825}{doi:10.5281/zenodo.25451825}}\par
\vspace{6pt}
{\color{sea}\hrule height 1pt}
\vspace{7pt}
\textbf{Abstract.}
For the connectivity profile of $m$ triangles sharing an edge, what order of finite differences suffices to recover the cost of a signed hypergraph cut representation? We charge positive and negative incident weights separately. The exact cost is $2^{m-1}$, although one bit per site suffices in a binary linear code. We require nonnegative realizations on all quotients with at most $K$ blocks and alternating signs at the empty set on every quotient. Adding even differences at arbitrary bases up to order $r$ recovers the exact cost precisely when $r\ge 2\lceil m/2\rceil$, for $4\le K\le\max(4,m)$, with $m,r\ge2$. The proof uses a positive decomposition of the central load and a simultaneous perturbation of both profiles. When both cutoffs are at most $m/5$, the ratio of relaxed to exact cost tends to zero exponentially. For eleven sites at order two, exact certificates give cost $13$ on six blocks and $16$ on seven.
\section{Introduction and related work}
A repeated bit on a set $T$ contributes one unit to a cut precisely when it meets both shores. Linear coding can reuse a bit in a different way. Consider five sites carrying
\[
             (t,\ u,\ u+t,\ v,\ v+t),\qquad t,u,v\in\BB.
\]
Either complete pair recovers $t$. Observing one coordinate of each pair leaves $t$ undetermined. Repeating this construction leads to a cut function whose exact representation by signed sums of repeated bits is expensive even if every subset is allowed as a support.
A test on a quotient identifies several sites. A difference at a nonempty base instead fixes some sites on a prescribed shore. These restrictions measure different aspects of a representation. We ask how far one can truncate the latter tests while still recovering the exact optimum. Theorem~\ref{sharp} answers this for a family of graphic matroids. Its proof uses no enumeration.

\textbf{Prior work.} Grishuhin \cite[eq.~(4.3), Thms.~4.1 and 4.5]{gri} gives the generator coefficients, the even basis and facets at fixed even edge size. Yamaguchi \cite[Thms.~3.2--3.6]{yam} treats bounded edge size, necessary signs and signed bases. Barritz \cite[Thm.~1.1 and \S4]{bar} studies five-block facets and the six-vertex cone. Our quotient tests include every valid inequality on each small quotient.

The coverage construction of Chakrabarty and Huang \cite[\S3]{ch} and extension problems \cite{bk} motivate Section~\ref{sec:scope}. B\'erczi et al.\ \cite[Thms.~4.12, 4.18, 5.10 and 7.4]{ber} study orders of alternation, signed decompositions and their costs. Here a single pair of profiles must work on every quotient, with a separate budget for each sign at each site. Our question is when these tests determine that budget.

\textbf{Scope.} We make no priority claim for the code family or its connectivity formula. For a generating space of $Z$-type stabilizers, Chu \cite[Lemmas~3.1--3.2]{chu} interprets the same rank defect as the minimum number of basis generators crossing a specified cut. The basis may depend on the cut. Our signed weights must reproduce all cuts simultaneously. We study exact equality and charge incident weight, with every site visible. Allowing auxiliary vertices and minimizing over their positions gives a different model \cite{bao}.
\section{Cut representations and quotient tests}\label{sec:setup}
Let $J$ be a finite set with at least two elements. We work in the space of real profiles $f:2^J\to\RR$ with $f(\varnothing)=0$ and $f(S)=f(J\sm S)$. Write
\[
 \chi_T(S)=\ind_{\{0<|T\cap S|<|T|\}},\qquad
 \HC(J)=\operatorname{cone}\{\chi_T:T\subseteq J,\ |T|\ge2\}.
\]
All vertices are visible. We sum over $|T|\ge2$ throughout. A cut has a prescribed shore, with no minimization over auxiliary vertices. For a representation $q=\sum_T c_T\chi_T$ define
\[
 P_i=\sum_{T\ni i}(c_T)_+,\qquad N_i=\sum_{T\ni i}(-c_T)_+,\qquad
 \rep(q)=\inf_{c}\max_{i\in J}\max(P_i,N_i).
\]
Here $a_+=\max(a,0)$ and coefficients are real unless restricted to integers by a superscript $\ZZ$. The cost counts the larger of the two sign loads at the worst site. In particular it differs from support size and from total absolute weight. Equivalently,
\begin{equation}\label{eq:split}
 \rep(q)=\inf_{\substack{x-y=q\\x,y\in\HC(J)}}\ell(x,y),
 \qquad \ell(x,y)=\max_{i\in J}\max\{x(\{i\}),y(\{i\})\}.
\end{equation}
Splitting coefficients by sign gives one inequality. Subtracting two realizations and cancelling common weights can only decrease each load, giving the other.

For a partition $\pi$ into nonempty blocks, let $f^\pi(A)=f(\bigcup_{B\in A} B)$ for $A\subseteq\pi$. A generator maps to the generator supported on the blocks it meets, or to zero if it meets at most one block. Write
\[
 M_X(f)=\sum_{A\subseteq X}(-1)^{|X|-|A|} f(A).
\]
For $X\ne\varnothing$ and $|T|\ge2$, Grishuhin's identity \cite[eq.~(4.3)]{gri}, given in summed form by Yamaguchi \cite[Lemma 4.6]{yam}, also in \cite[proof of Lemma 2.1]{bar}, reads
\begin{equation}\label{eq:mob}
 M_X(\chi_T)=-\ind_{\{X=T\}}-(-1)^{|X|}\ind_{\{X\subseteq T\}}.
\end{equation}
Indeed, expand $\chi_T(A)=1-\ind_{\{A\cap T=\varnothing\}}-\ind_{\{T\subseteq A\}}$ and sum.
For $2\le K\le |J|$ let $\mathcal R_K(J)$ consist of profiles satisfying both conditions
\begin{align}
 f^\pi&\in\HC(\pi) &&\text{for every partition with }|\pi|\le K,\label{eq:local}\\
 (-1)^{|X|}M_X(f^\pi)&\le0 &&\text{for every partition and }\varnothing\ne X\subseteq\pi.\label{eq:sign}
\end{align}
On one block the cone is $\{0\}$. Define $\loc(q)$ by replacing $\HC(J)$ in \eqref{eq:split} with $\mathcal R_K(J)$. The pair $x,y$ is fixed \emph{before} any partition is chosen. Its realizations may vary across partitions. Loads are evaluated on original singletons. Equation~\eqref{eq:mob} implies $\HC(J)\subseteq\mathcal R_K(J)$, with equality at $K=|J|$. For $K\ge4$, condition~\eqref{eq:local} implies submodularity by partitioning into the nonempty regions of any two sets.

We call this the \emph{baseline} relaxation. We now specify the additional tests.

\subsection{Differences with a prescribed base}
For disjoint $X,B$ with $X\ne\varnothing$ write
\[
 \Delta_X f(B)=\sum_{A\subseteq X}(-1)^{|X|-|A|} f(B\cup A).
\]
Thus $M_X(f)=\Delta_X f(\varnothing)$. With $C=J\sm(B\cup X)$, expansion of the two monochromatic cases gives
\begin{equation}\label{base}
 \Delta_X\chi_E(B)=-\ind_{\{X\subseteq E\}}
 \left((-1)^{|X|}\ind_{\{B\cap E=\varnothing\}}+\ind_{\{C\cap E=\varnothing\}}\right).
\end{equation}
Compare the coverage-atom calculation in \cite[Lemma~4.7]{ber}. Missing any variable of $X$ gives cancellation. Otherwise the all-zero case can occur only at $A=\varnothing$, and the all-one case only at $A=X$. For odd order and both fixed shores nonempty, adjoining one element of $B$ or of $C$ to $X$ gives opposite signs. With one fixed shore empty, symmetry reduces the sign to \eqref{eq:sign}. This distinction matters for comparisons with weak alternation \cite[Remark 4.16]{ber}.

For each integer $r\ge2$ write $\mathcal R_{K,r}(J)$ for the profiles in $\mathcal R_K(J)$ satisfying
\begin{equation}\label{even}
 \Delta_X f^\pi(B)\le0\qquad (X\cap B=\varnothing,\quad 2\le |X|\le r,\quad |X|\text{ even})
\end{equation}
on every partition $\pi$ for all such $X,B\subseteq\pi$. We minimize over real profiles,
\[
 \beta_{K,r}(q)=\inf\{\ell(x,y): x-y=q,\quad x,y\in\mathcal R_{K,r}(J)\}.
\]
 The order counts blocks. Equation~\eqref{base} proves validity for $\HC$. A block increment telescopes into single-site increments in any fixed internal order. Multiplying the expansions for disjoint blocks gives a sum of site differences of the same order at possibly different bases. Hence it suffices to check \eqref{even} on the discrete partition. We retain \eqref{eq:sign} separately at all orders. For $K\ge4$, $\beta_{K,2}=\loc$ by submodularity.
\begin{lem}\label{four}
For a symmetric normalized profile, submodularity and \eqref{eq:sign} imply \eqref{eq:local} for $K=4$ whenever $|J|\ge4$.
\end{lem}
\begin{proof}
This follows from Grishuhin \cite[eq.~(4.3), Thm.~4.1]{gri}; we include the short argument. Let $|\pi|=4$. A singleton cut vanishes, and the cut of a triple is half the sum of the cuts of its three pairs, since a shore splitting the triple splits exactly two of them. Hence $\HC(\pi)$ is generated by the six pair cuts and the cut of the complete edge. Symmetric normalized functions on four blocks form a space of dimension seven, and the two tests below recover the seven coefficients, so these cuts form a basis (the even basis) and membership is equivalent to nonnegativity of the coefficients. By \eqref{eq:mob}, $M_\pi$ vanishes on pair cuts and equals $-2$ on the complete edge, so the coefficient of the complete edge is $-M_\pi(f^\pi)/2\ge0$ by \eqref{eq:sign}. For a pair $\{u,v\}$ fix the other two blocks on opposite shores and take $\Delta_{\{u,v\}}f^\pi(B)$ with $B$ one of them. By \eqref{base}, only the cut of $\{u,v\}$ contributes, with multiplier $-2$. Submodularity survives identification, so this difference is nonpositive and the coefficient is nonnegative. Coarser partitions inherit realizations by contraction.
\end{proof}

\section{An exact separation for a binary code}\label{sec:code}
Fix $m\ge1$. Write $L_i=\{a_i,b_i\}$ for $m$ disjoint pairs, $R=\bigcup_i L_i$ and $J=\{0\}\sqcup R$. The code $\core_m$ is the image of
\[
 (t,u_1,\ldots,u_m)\longmapsto (t,u_1,u_1+t,\ldots,u_m,u_m+t)
 \qquad\text{over }\BB.
\]
For a linear code $C$, let $r_C(S)$ be the dimension of its projection to $S$ and put $\lambda_C(S)=r_C(S)+r_C(J\sm S)-r_C(J)$. Write $q_m=\lambda_{\core_m}$. This is the connectivity function of the column matroid \cite{ox}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\coordinate (P) at (0,0);\coordinate (Q) at (3.5,0);
\foreach \z/\i in {1.1/1,-1.1/2}{
 \draw[ink,thick] (P)--(1.75,\z)--(Q);
 \fill[ink] (1.75,\z) circle(2pt);
}
\draw[sea,very thick] (P)--(Q);
\fill[ink] (P) circle(2pt) (Q) circle(2pt);
\node[above] at (.7,.5) {$a_1$};\node[above] at (2.8,.5) {$b_1$};
\node[below] at (.7,-.5) {$a_2$};\node[below] at (2.8,-.5) {$b_2$};
\node[sea,above] at (1.75,0) {$0$};
\node[anchor=west,text width=9.4cm,align=left] at (4.35,0)
{\textbf{Two triangles, five sites.} The sites are the graph edges. Removing the incidence row of the left vertex gives columns $e_0,e_i,e_0+e_i$ in the indicated roles. With $m$ triangles this gives the cycle matroid of the book graph.};
\end{tikzpicture}
\end{center}
For $A\subseteq R$, let $s(A)$ count split pairs and $c(A)$ indicate the presence of a complete pair. Modulo $e_0$, each pair met contributes one independent dimension. Without the central column, we recover $e_0$ exactly when some complete pair is present. Otherwise every selected column has a private noncentral coordinate. Since $r_{\core_m}(J)=m+1$,
\begin{equation}\label{eq:q}
 q_m(A)=s(A)+c(A),\qquad q_m(A\cup\{0\})=s(A)+c(R\sm A).
\end{equation}

Each site of this code carries one bit. This is optimal even among differences of binary linear code profiles when charging the larger local projection dimension of either code, since all singleton values of $q_m$ equal one.
\begin{thm}[Sharp order of recovery]\label{sharp}
Let $m\ge2$, $4\le K\le\max(4,m)$, and $r\ge2$ be integers. Put $s_m=2\lceil m/2\rceil$. Then
\[
 \boxed{\quad\beta_{K,r}(q_m)=\rep(q_m)=2^{m-1}
 \quad\Longleftrightarrow\quad r\ge s_m.\quad}
\]
For $2\le r<s_m$ the relaxed cost is at most $2^{m-1}-(m-1)/(2m)$.
\end{thm}
The sufficient direction holds for every admissible $K$, even without \eqref{eq:local}. The lower cutoff of two is a convention. For $m=2$, the baseline already recovers the optimum. The strict improvement below $s_m$ is for real profiles. The theorem leaves the optimal approximation factor below the threshold open.

\subsection{An optimal signed representation}
\begin{thm}\label{th:exact}
For all $m\ge1$, $\rep(q_m)=\rep^{\ZZ}(q_m)=2^{m-1}$. The optimum is unchanged if only the two loads at site $0$ are charged.
\end{thm}
\begin{proof}
Set $L_I=\bigcup_{i\in I}L_i$, $D_I=\{0\}\cup L_I$ and $d_I=(-1)^{|I|+1}$. Then
\begin{equation}\label{eq:primal}
 q_m=\sum_{\varnothing\ne I\subseteq[m]}d_I\chi_{D_I}
       -\sum_{I\subseteq[m],\,|I|\ge2}d_I\chi_{L_I}.
\end{equation}
On $A\subseteq R$, the difference $\chi_{D_I}-\chi_{L_I}$ equals $\ind_{\{L_I\subseteq A\}}$ for nonempty $I$. Inclusion-exclusion gives $c(A)$ and the unpaired terms give $s(A)$. Complement symmetry suffices. At the centre the positive and negative counts are $2^{m-1}$ and $2^{m-1}-1$. At an endpoint of $L_i$ each $I\ni i$ of size at least two contributes once to each sign, and $\{i\}$ contributes one extra positive term.

Define $F(f)=\sum_{I\subseteq[m]}(-1)^{|I|}M_{D_I}(f)$, including $I=\varnothing$. By \eqref{eq:mob}, $M_{D_I}(\chi_T)=\ind_{\{D_I\subsetneq T\}}$. Thus $F(\chi_T)=0$ if $0\notin T$. Otherwise, with $B=\{i:L_i\subseteq T\}$,
\[
 F(\chi_T)=\sum_{I\subseteq B}(-1)^{|I|}-(-1)^{|B|}\ind_{\{T=D_B\}}
 =\ind_{\{B=\varnothing\}}-(-1)^{|B|}\ind_{\{T=D_B\}}.
\]
The two indicators cannot both be one. Hence $|F(\chi_T)|\le\ind_{\{0\in T\}}$ and $F(\chi_{D_I})=d_I$ for $I\ne\varnothing$. By \eqref{eq:primal}, $2^m-1=F(q_m)\le P_0+N_0$. Since $P_0-N_0=q_m(\{0\})=1$, the lower bound follows.
\end{proof}

\textbf{Five sites.} For $m=2$, $M_{D_{\{1\}}}(q_2)=-1$ alone forces $N_0\ge1$. The particular facets in \cite[Thm.~1.1]{bar} all hold at $q_2$. In the even basis the pair coefficients are $3/4$ within triangles and $1/4$ otherwise. The four-site coefficients are $1/2$ when the centre is omitted and $-1/2$ otherwise, by the triple and five-edge replacements \cite[Lemma 2.1]{bar}. The mixed inequalities in \cite[eq.~(2.4)]{bar} hold while the four inequalities $b_u\ge0$ for $u\in R$ (the coefficients omitting $u$) fail.

\textbf{Plan of proof.} The upper bound in Theorem~\ref{th:exact} supplies a feasible pair at every level. To prove exact recovery we must control the same cost for profiles without global positive representations. For necessity we perturb the two parts of \eqref{eq:primal} together.

\section{Proof of Theorem~\ref{sharp}}
\subsection{Decomposing the central load}
For $A\subseteq R$ define $v_f(A)=f(A\cup\{0\})-f(A)$. Then $v_f(R\sm A)=-v_f(A)$. Choose a transversal $B$ uniformly, selecting one endpoint independently from each pair. Write $T_S=L_S\sm B$ and put
\[
 g_f(S)=\mathbb E_B v_f(B\cup T_S),\qquad
 w_I(f)=-\Delta_I g_f(\varnothing)\quad(\varnothing\ne I\subseteq[m]).
\]
\begin{lem}\label{positive}
Let $m\ge2$ and let $f$ be a normalized complement-symmetric profile on the paired set $J$ of Section~\ref{sec:code}. If $f$ satisfies \eqref{eq:sign} and \eqref{even} at $r=s_m$, then
\[
 w_I(f)\ge0,\qquad \sum_{I\ne\varnothing} w_I(f)=f(\{0\}).
\]
Only the discrete tests containing the centre are needed.
\end{lem}
\begin{proof}
Complementing the transversal gives $g_f(\varnothing)=0$, and $g_f([m])=-f(\{0\})$. Inversion gives the sum. For $k=|I|$ odd, $-w_I$ averages $\Delta_{\{0\}\cup T_I}f(B)$ of even order $k+1\le s_m$.

For $k$ even, condition on the choices within $I$. Set $P=B\cap L_I$, $D=B\sm P$, $D'=(R\sm L_I)\sm D$ and $H(A)=\Delta_{T_I}v_f(A)$. Complementing within $T_I$ and using antisymmetry gives
\[
 H(P\cup D)=(-1)^{k+1}H(D')=-H(D').
\]
If $k<m$, each increment of $H$ along an element of $P$ is nonpositive by \eqref{even} at order $k+2\le s_m$. Since $D$ and $D'$ have the same conditional law, we obtain the explicit certificate, for any ordering $P=\{p_1,\ldots,p_k\}$ and $P_j=\{p_1,\ldots,p_j\}$,
\[
 2w_I(f)=\mathbb E[H(D)-H(B)]
 =-\mathbb E\sum_{j=1}^k\Delta_{\{0,p_j\}\cup T_I}f(D\cup P_{j-1}).
\]
Here $P_0=\varnothing$ and the expectations include the initial choices. If $k=m$ is even, $H(B)=-H(\varnothing)\le0$ by \eqref{eq:sign} at odd order $m+1$. This avoids order $m+2$ at arbitrary bases.
\end{proof}
For $q_m$ the split count cancels. Completing any nonempty collection of pairs produces a full pair on exactly one shore. Hence $g_{q_m}(S)=-\ind_{\{S\ne\varnothing\}}$ and $w_I(q_m)=d_I$. By linearity $w_I(x)\ge1$ for each odd $I$ in any feasible pair at $r\ge s_m$. Summation gives $x(\{0\})\ge2^{m-1}$. This proves sufficiency even when only the centre is charged.

\subsection{Necessity by a common subtraction}\label{necessity}
Suppose $m\ge3$ and $2\le r<s_m$. Write $x_0,y_0$ for the positive and unsigned negative parts of \eqref{eq:primal}. Put
\[
 E_i=J\sm L_i,\qquad z=\frac1{2m}\sum_i\chi_{E_i},
 \qquad x=x_0-z,\qquad y=y_0-z.
\]
Every endpoint belongs to $m-1$ of the $E_i$ and the centre belongs to all $m$. Thus $x-y=q_m$ and the cost is $2^{m-1}-(m-1)/(2m)$.

Let $\Pi$ denote the part containing $\chi_J$, namely $x_0$ for odd $m$ and $y_0$ for even $m$. The other part contains every $\chi_{E_i}$ with unit coefficient, so remains in the cone after subtraction. By parity, $\Pi$ contains all of
\[
 \chi_J,\qquad \chi_{R\sm L_i},\qquad \chi_{J\sm(L_i\cup L_j)}\quad(i\ne j).
\]
Here $m-1\ge2$ and $m-2\ge1$ ensure the indicated terms occur.

Orient each linear test to be nonnegative. By \eqref{eq:mob} and \eqref{base} its value on each generator lies in $\{0,1,2\}$, so its value on $z$ is at most one. Whenever it detects an $E_i$ with strictly positive value, it suffices to find one generator of $\Pi$ with strictly positive value.

\textbf{Empty base.} On any quotient the full edge works. Indeed, a positive test requires containment of $X$ in the image support and, for odd $|X|$, strict containment. The full support preserves these requirements.

\textbf{Arbitrary base.} On the discrete partition a positive test $-\Delta_X\chi_{E_i}(B)$ remains positive on any subedge containing $X$. If $0\notin X$, use $R\sm L_i$. Otherwise
$|X|-1\le s_m-3\le m-2$ by evenness. Hence $X$ misses another pair $L_j$ and we use $J\sm(L_i\cup L_j)$. Telescoping handles all quotients.

\textbf{Quotient membership.} Lemma~\ref{four} settles $K=4$. For $K\le m$, ignore collapsed edges. If the image of $E_i$ is full, use $J$. Otherwise it meets at most $m-2$ blocks outside the central block. Mark one pair represented in $E_i$ in each such block. Among the $m-1$ available pairs some $j$ remains unmarked. Removing $L_j$ preserves the image, including the central block. Thus each required support has weight at least one in the image of $\Pi$, while all deductions together weigh at most $1/2$. This gives a positive realization and finishes Theorem~\ref{sharp}. \hfill$\square$

\textbf{First failed order.} Take $B=\{a_1\}$ and $X=\{0,a_2,\ldots,a_m\}$, adjoining $b_2$ for odd $m$. Among edges of $\Pi$ only $J$ contains $X$, and it meets both fixed shores. Among the $E_i$ only $E_1$ contains $X$, missing $B$ and meeting its opposite fixed shore. Thus $\Delta_X(\Pi-z)(B)=1/(2m)>0$ at order $s_m$.

\section{Structure of the transversal weights}
For any profile $f$, the sum identity of Lemma~\ref{positive} holds without signs. Hence for any target $q$ the relaxed cost at order $s_m$ is at least
\[
 \frac12\left(\sum_{I\ne\varnothing}|w_I(q)|+|q(\{0\})|\right).
\]
Indeed, the two central loads sum to at least the first term inside parentheses and differ by $q(\{0\})$. This seminorm is exact for $q_m$. The map $w$ sends the cut cone onto the nonnegative orthant since $v_{\chi_{D_I}}(B\cup T_S)=-\ind_{\{I\subseteq S\}}$ for nonempty $I$. If $f(\{0\})>0$ under the lemma's hypotheses, $-g_f/f(\{0\})$ is a belief function with masses $w_I/f(\{0\})$ \cite{sha,grab}. If the load vanishes, all masses vanish.

The functional from Theorem~\ref{th:exact} satisfies $F(f)=\sum_{I\ne\varnothing}d_Iw_I(f)$. On pair $i$ let $\Omega_i^0,\Omega_i^1,\Omega_i^2$ evaluate at the empty set, average over the two singletons, and evaluate at the full pair, respectively. Operators on distinct pairs commute. In $F$, exclusion of $i$ gives $\Omega_i^0$ and inclusion gives $-(\Omega_i^2-2\Omega_i^1+\Omega_i^0)$. Hence
\[
 F(f)=\prod_i(2\Omega_i^1-\Omega_i^2)v_f.
\]
Write each factor as $\Omega_i^1-(\Omega_i^2-\Omega_i^1)$. Choosing the difference on $I$ gives $(-1)^{|I|}\Delta_I g_f(\varnothing)$, with the empty term zero. These averages resemble probabilistic interaction indices \cite{fuj,mar}, with bases constrained by the pairs.

\begin{prop}
For $m\ge2$, replace the uniform transversal by a law $\mu$ on the binary choices $b\in\{0,1\}^m$. Both conclusions of Lemma~\ref{positive} hold for every profile satisfying its hypotheses precisely for the uniform law if $m$ is odd, and for
$\mu(b)=2^{-m}(1+\theta(-1)^{\sum b_i})$, $|\theta|\le1$, if $m$ is even.
\end{prop}
\begin{proof}
Fix $j\notin I$ with $|I|$ even and positive, and choices $u$ on $I$. Take the edge containing $0$, the endpoints opposite $u$ on $I$, and an endpoint $e$ of pair $j$. Its central marginal is the indicator that none of its endpoints is present minus the indicator that all are present. The full difference vanishes unless $B_I=u$ (a variable otherwise has no effect). In this case even parity gives
\[
 w_I=\Pr(B_I=u,e\in B)-\Pr(B_I=u,e\notin B).
\]
Exchanging $e$ for its mate forces equality by positivity. For empty $I$ the sum identity on $\chi_{\{0,e\}}$ forces balance since it requires $g(\varnothing)=0$.

For odd $m$ take $|I|=m-1$. Adjacent cube masses agree. For even $m$ apply the same reasoning inside each $(m-1)$-coordinate marginal with $|I|=m-2$. When $m=2$, the empty-$I$ argument above already gives both one-coordinate balances. All such marginals are uniform, so adjacent masses sum to $2^{1-m}$, giving the displayed family by connectivity. Conversely these laws are complement invariant. Every nonempty $S$ forgets the choices on $S$, so uniform proper marginals preserve $g(S)$, and symmetry preserves $g(\varnothing)$.
\end{proof}
The minimum universal support is consequently $2^m$ or $2^{m-1}$ respectively. Complement symmetry alone fails for $m=3$. Equal mass on all-$a$ and all-$b$ gives $w_{\{1,2\}}=-1/2$ on the edge $\{0,b_1,b_2,b_3\}$.

\subsection{A scalar certificate and the effect of the block budget}
Let $\mathcal T$ consist of all subsets of $R$ containing at most one element of each pair. The following formula uses partial transversals, including the empty set.
\[
 \Lambda_m(f)=\tfrac12\left[f(\{0\})-
 \sum_{A\in\mathcal T}(-1)^{m-|A|}v_f(A)\right].
\]
Complementation exchanges $\Omega_i^0$ and $\Omega_i^2$ and fixes $\Omega_i^1$ by exchanging the two singletons. Since it negates $v_f$, the signed sum above equals $\prod_i(2\Omega_i^1-\Omega_i^0)v_f=-F(f)$. Splitting the weights by parity gives
\[
 \Lambda_m(f)=\frac{f(\{0\})+F(f)}2
 =\sum_{|I|\ {\rm odd}}w_I(f),\qquad
 f(\{0\})-\Lambda_m(f)=\sum_{\substack{|I|\ {\rm even}\\I\ne\varnothing}}w_I(f).
\]
For every profile satisfying \eqref{eq:sign} and \eqref{even} through $s_m$, Lemma~\ref{positive} gives $0\le\Lambda_m(f)\le f(\{0\})$. Pair permutations need not preserve $f$. Since $w_I(q_m)=d_I$, we have $\Lambda_m(q_m)=2^{m-1}$.

For $m\ge3$, $4\le K\le\max(4,m)$ and $2\le r<s_m$, the feasible split of Section~\ref{necessity} has $x(\{0\})=2^{m-1}-1/2$. In fact, for nonempty $I$, $\Lambda_m(\chi_{D_I})=(1+d_I)/2$ by the formula for $F$, while $\Lambda_m(\chi_{L_I})=0$. Hence $\Lambda_m(x_0)=2^{m-1}$ and $\Lambda_m(y_0)=0$. Each subtracted edge uses $m-1$ complete pairs and the centre. Thus
\[
 \Lambda_m(x)-x(\{0\})=\tfrac12\quad(m\text{ odd}),\qquad
 \Lambda_m(y)=-\tfrac12\quad(m\text{ even}).
\]
Thus $\Lambda_m(x)\le x(\{0\})$ fails for odd $m$ and $\Lambda_m(y)\ge0$ fails for even $m$.

\begin{prop}\label{budget}
For integers $m\ge2$, $4\le K\le2m+1$ and $r\ge2$, put
\[
 a=2\left\lfloor\frac{\max(r,K-2)}2\right\rfloor,\qquad d=\min(m,a).
\]
Then every feasible split for $\beta_{K,r}(q_m)$ has $x(\{0\})\ge 2^{d-1}$. In particular $K\ge s_m+2$ implies $\beta_{K,2}(q_m)=\rep(q_m)$.
\end{prop}
\begin{proof}
A test of even order $k\le K-2$ involves $k$ disjoint variable blocks. Merge the remaining sites on each fixed shore into one block, dropping empty blocks. This leaves at most $K$ blocks. Membership on that quotient implies the test by \eqref{base}. Thus all even orders through $a$ are available, for both profiles on every partition.

Keep $0$ alone and retain pairs $1,\ldots,d$. For each $i>d$, send $a_i$ to the block of $a_1$ and $b_i$ to that of $b_1$. Denote the projected profiles by $x',y'$ and label the quotient by the retained sites. Each extra pair repeats the state of $L_1$, preserving the existence of a complete pair on either shore. Only the split count changes. Thus $x'-y'=q_d+(m-d)\chi_{L_1}$ by \eqref{eq:q}.

Every partition of the quotient lifts to a partition of $J$. Both profiles therefore inherit \eqref{eq:sign} and the even tests through $a$. Since $2\le d\le a$ and $a$ is even, $s_d\le a$. Lemma~\ref{positive} applies to both profiles. The extra edge has zero central marginal, so
\[
 x(\{0\})=x'(\{0\})\ge\Lambda_d(x')=\Lambda_d(y')+2^{d-1}\ge2^{d-1}.
\]
If $K\ge s_m+2$ then $d=m$, already at $r=2$. Theorem~\ref{th:exact} supplies the matching upper bound.
\end{proof}
For $m\ge4$ let $K^*(m)$ be the least $K\ge4$ giving exact recovery at order two. Theorem~\ref{sharp} and Proposition~\ref{budget} leave only
\[
 m+1\le K^*(m)\le 2\lceil m/2\rceil+2 .
\]
The lower bound $2^{d-1}$ of Proposition~\ref{budget} need not be tight when $d<m$: Proposition~\ref{prop:finite} gives $13>8$ at $(m,K,r)=(5,6,2)$. The upper endpoint can be strict: $K^*(5)=7<8$.

\section{Local tests versus global load}\label{sec:gap}
\begin{thm}\label{th:gap}
Let $m\ge2$ and $4\le K\le 2m+1$. Put $d_0=\min(m,2\lfloor(K-2)/2\rfloor)$. Then
\begin{equation}\label{eq:bound}
 2^{d_0-1}\ \le\ \loc(q_m)\
 \le\ 2^{1+\lfloor m/3\rfloor}+\sum_{j=0}^{K-2}\binom{2m}{j}.
\end{equation}
The upper bound uses a single pair $x,y$ of binary linear code profiles. The profile $y$ belongs to $\HC(J)$ and both profiles have nonnegative integer representations on every quotient with at most $K$ blocks. For $K=\lfloor m/5\rfloor$, or any smaller admissible $K$, the ratio $\loc(q_m)/\rep(q_m)$ tends to zero exponentially in $m$.
\end{thm}

\textbf{Lower bound.}
Apply Proposition~\ref{budget} with $r=2$. This uses the tests forced by quotient membership. For comparison, mapping all extra pairs onto the first retained pair while retaining $\lfloor(K-1)/2\rfloor$ pairs and keeping the centre separate would give only $2^{\lfloor(K-1)/2\rfloor-1}$ by the global cut-cone bound on that quotient. The even differences can certify a larger number of pairs.

\textbf{Scale.} For example, $m=17$ and $K=6$ give the explicit upper bound $53\,020$, below $65\,536$. The smaller example in Proposition~\ref{prop:finite} requires a separate certificate.

\subsection{Two estimates for a quotient}
Write $p=\sum_i\chi_{L_i}$ and $h=q_m-p$. The value of $h$ indicates a complete pair on the shore away from $0$. Fix any partition $\pi$, write $o$ for the block containing $0$, and put $V=\pi\sm\{o\}$. Each pair avoiding $o$ gives an edge between its blocks, possibly a loop. Discard pairs touching $o$. They can never witness $h$ on the opposite shore. Let $\gamma(A)$ indicate that $A\subseteq V$ is independent in this graph, with looped vertices forbidden. Then
\begin{equation}\label{eq:g}
 h^\pi(A)=1-\gamma(A),\qquad h^\pi(A\cup\{o\})=1-\gamma(V\sm A).
\end{equation}

\begin{lem}\label{lem:ind}
If a graph with at most $e$ edges allows loops and parallel edges, its signed independent set count $Z(G)=\sum_{I\ {\rm independent}}(-1)^{|I|}$ satisfies $|Z(G)|\le 2^{\lfloor e/3\rfloor}$.
\end{lem}
\begin{proof}
Delete looped vertices and merge parallel edges. Remove vertices of current degree at least three until none remains, then delete one vertex per remaining cycle. Each initial removal eliminates at least three edges. Each residual cycle uses at least three of the remaining edges. The deleted set $\Phi$ in the simple graph has size at most $\lfloor e/3\rfloor$ and leaves a forest.

For a forest, $|Z|\le1$. An isolated vertex gives cancellation. Otherwise, at the neighbour $v$ of a leaf use $Z(G)=Z(G-v)-Z(G-N[v])$, where $N[v]$ is the closed neighbourhood. The first term vanishes, and induction applies to the second, starting with $Z(\varnothing)=1$. Conditioning on the independent subset chosen in $\Phi$ leaves an induced forest, so $|Z(G)|\le 2^{|\Phi|}$. This is the feedback vertex set bound of Engstr\"om \cite{eng}, with an elementary proof as in \cite[Theorem 2.2]{lm}. Disjoint triangles attain equality when $3\mid e$.
\end{proof}

\subsection{Paying for all quotient coefficients at once}
Set $D_m=2^{\lfloor m/3\rfloor}$ and $\bar \gamma(A)=\gamma(V\sm A)$. We use $M_\varnothing(f)=f(\varnothing)$ when needed. For every $U\subseteq V$,
\begin{equation}\label{eq:both}
 |M_U(\gamma)|\le D_m,\qquad |M_U(\bar \gamma)|\le D_m .
\end{equation}
The first coefficient is $Z(G[U])$ up to sign. In the second, change variables to $Y=U\sm A$ to obtain
\begin{equation}\label{eq:forced}
 M_U(\bar \gamma)=\sum_{Y\subseteq U}(-1)^{|Y|}\gamma((V\sm U)\cup Y).
\end{equation}
If $V\sm U$ is not independent the sum is zero. Otherwise delete all its neighbours from $U$. The remaining sum is a signed independent set count. Lemma~\ref{lem:ind} applies in both cases.

\begin{lem}\label{lem:lifts}
For nonempty $U\subseteq V$, put $a_U=M_U(\bar \gamma)$. Then
\begin{equation}\label{eq:lifts}
 h^\pi=\sum_{\varnothing\ne U\subseteq V} a_U\chi_{\{o\}\cup U},
 \qquad |a_U|\le \prod_{B\in U}|B|.
\end{equation}
\end{lem}
\begin{proof}
On the shore $\{o\}\cup A$ the displayed sum is
$\sum_{U\ne\varnothing}a_U-\sum_{\varnothing\ne U\subseteq A}a_U
=\bar \gamma(V)-\bar \gamma(A)=1-\bar \gamma(A)$ by inversion. Use \eqref{eq:g} and complement symmetry. This is rooted cut inversion \cite[Lemma 4.1]{yam}.

For the estimate, separate those blocks in $U$ containing at least two original sites. Denote their number by $b$. In \eqref{eq:forced} fix which of these $b$ blocks are chosen. Together with $V\sm U$, they must be independent. Their neighbours are unavailable. All remaining choices are among singleton blocks, each incident to at most one original pair. Their induced graph is a matching with possible isolated vertices. Its signed independent set count has modulus at most one, including for the empty graph. Thus $|a_U|\le2^b\le\prod_{B\in U}|B|$.
\end{proof}

\textbf{A stress case.} For $m\ge4$ and $K\ge5$, put any pairs beyond the fourth entirely in $o$. Let three pairs form a triangle on three blocks $U$. Send one endpoint of a fourth pair to $o$ and the other to a new block. Then $U$ is proper, and \eqref{eq:forced} gives $a_U=1-3=-2$. A single unit at the destination would be insufficient. Each triangle block has two original sites, giving eight distinct lifts.

\textbf{The global pair.} Fix
\begin{equation}\label{eq:witness}
 y=2D_m\chi_J+
 \sum_{\substack{W\subseteq R\\1\le|W|\le K-2}}\chi_{\{0\}\cup W},
 \qquad x=y+q_m.
\end{equation}
These are binary linear code profiles. Each summand of $y$ is a repetition code and direct sum adds projection dimensions. For $x$, take the direct sum with $\core_m$. Every summand of $y$ contains $0$, and every singleton of $q_m$ has value 1. Thus the cost is the right side of \eqref{eq:bound}, with the $j=0$ term accounting for this last unit.

Suppose $2\le|\pi|\le K$. If $\varnothing\ne U\subsetneq V$, then $|U|\le K-2$. Choosing one original site from each block in $U$ gives $\prod_{B\in U}|B|$ distinct sets $W$ in \eqref{eq:witness}, all mapping to $\{o\}\cup U$. Different $U$ use disjoint families of sets $W$. Their unit weights cover any negative coefficient in \eqref{eq:lifts}. For $U=V$ the full edge contributes $2D_m$ and \eqref{eq:both} suffices. Hence $y^\pi+h^\pi$ has a nonnegative integer realization. Adding $p^\pi$ proves \eqref{eq:local} for $x$. A one-block quotient is zero.

\subsection{Signs on arbitrarily large quotients}
Consider \emph{any} partition with at least two blocks, including the discrete partition. If $\varnothing\ne X\subseteq V$, then $M_X(h^\pi)=-M_X(\gamma)$. If $X=\{o\}\cup U$, then $M_X(h^\pi)=M_U(\gamma)-M_U(\bar \gamma)$, including $U=\varnothing$. Thus $|M_X(h^\pi)|\le2D_m$ by \eqref{eq:both}.

By \eqref{eq:mob}, the signed coefficient $(-1)^{|X|}M_X$ of the full quotient edge equals $-1$ on proper nonempty $X$ and $-2$ on the full set of even cardinality. On the full set of odd cardinality, complementary terms cancel for every symmetric function. The first summand of $y$ therefore covers every adverse sign from $h^\pi$. The remaining summands and $p^\pi$ already satisfy \eqref{eq:sign}. This proves feasibility of \eqref{eq:witness} with the same $x,y$ on all partitions.

\textbf{Rate.} For $K\le m/5$, set $t=1/9$. Then
\[
 \sum_{j=0}^{K-2}\binom{2m}{j}
 \le t^{-m/5}(1+t)^{2m}
 =\big[9^{1/5}(10/9)^2\big]^m.
\]
The base is less than $1.916$. Since $2D_m\le 2\cdot 2^{m/3}$, division by $2^{m-1}$ proves Theorem~\ref{th:gap}. More generally $K\le \alpha m$ works for $0<\alpha<1$ whenever $2H_2(\alpha/2)<1$, by taking $t=\alpha/(2-\alpha)$, where $H_2(u)=-u\log_2u-(1-u)\log_2(1-u)$. No claim of optimality is intended. \hfill$\square$

\subsection{Empty signs do not imply transversal positivity}
At $m=3$, $K=4$ the construction gives
\[
 x=q_3+4\chi_J+\sum_{1\le|W|\le2,\ W\subseteq R}\chi_{\{0\}\cup W}.
\]
This profile satisfies every baseline test but $w_{\{1,2\}}(x)=-1$. Indeed the full edge contributes only to $w_{[3]}$. A short edge must meet both pairs to contribute. It then uses exactly one endpoint of each. If either indicated endpoint is already selected, one increment has no effect. If neither is selected, the four marginal values are $1,0,0,-1$, again giving zero mixed difference. Thus only $q_3$ contributes to this coordinate.

This example isolates the extra hypothesis in Lemma~\ref{positive}. It shows failure of positivity even on a binary code profile. The example itself has large load. The separate subtraction argument of Section~\ref{necessity} establishes the strict cost improvement.

\subsection{Truncation at arbitrary bases}
\begin{cor}\label{bothgap}
For $m\ge2$, $4\le K\le 2m+1$ and $r\ge2$,
\[
 2^{d-1}\le\beta_{K,r}(q_m)\le
 2^{1+\lfloor m/3\rfloor}+\sum_{j=0}^{K-2}\binom{2m}{j}
 +\sum_{\substack{2\le j\le\min(r,2m+1)\\j\ {\rm even}}}\binom{2m}{j-1}.
\]
In particular the exponential ratio bound persists when both $K,r\le m/5$.
\end{cor}
\begin{proof}
Here $d$ and the lower bound are from Proposition~\ref{budget}. To both profiles in \eqref{eq:witness} add one copy of each even edge of size at most $r$. The new load per site is exactly the last sum in addition to the old load. All previous tests persist. On a shore away from the centre, with endpoint indicators $u_i,v_i$, we have
\[
 h=1-\prod_i(1-u_iv_i).
\]
For nonempty $X$ avoiding the centre, each pair contributes a fixed value, a first difference or a mixed difference of its factor, of modulus at most one. For the other central state use complemented variables. An increment including the centre subtracts the two expressions. If exactly one endpoint of some pair is varied, its two factors are $-v$ and $1-v$ for the fixed mate $v\in\{0,1\}$, so one product vanishes. Otherwise each varied pair contributes $-1$ in both products, and the remaining factors are zero or one. Thus $|\Delta_X h(B)|\le1$, also for the centre alone since $h$ is Boolean. At each tested even order the added edge $X$ contributes $-2$ at every base, and the other added edges have the correct sign. Apply telescoping and the same binomial estimate as before.
\end{proof}
The added edges are repetition codes. In particular the binary and integral witness properties persist. The same entropy condition applies with $\max(K,r)\le\alpha m$. For real profiles alone, half a copy of each added edge suffices, halving the last sum.
\section{Consequences and limits}\label{sec:scope}
\begin{cor}\label{cor:facet}
For every $m\ge20$, with $K=\lfloor m/5\rfloor$, some facet inequality of $\HC(J)$ is not implied by all inequalities pulled back from at most $K$ blocks together with every quotient sign \eqref{eq:sign}. A separating example $x$ is the connectivity profile of a binary linear code with grouped coordinates.
\end{cor}
\begin{proof}
For $m\ge20$, the ratio bound $4\cdot 2^{-2m/3}+2(0.958)^m$ is below one and decreasing. Thus \eqref{eq:witness} has cost below $2^{m-1}$. If $x\in\HC(J)$ then $y\in\HC(J)$ would contradict Theorem~\ref{th:exact}. More explicitly, $F(x)\ge2^m-1-y(\{0\})>x(\{0\})$, violating a valid inequality. The cone is polyhedral, pointed by nonnegativity and full dimensional in the profile space by rooted inversion. Hence some facet inequality fails at $x$. All the proposed tests hold at $x$, so they cannot imply that inequality.
\end{proof}

\textbf{Why the full edge matters.}
Let $m=3t$ with $t$ odd and $3t>K-1$. Identify the endpoints of each group of three pairs to form a triangle on three blocks, using disjoint triangles and leaving the centre alone. For $X=V$, $(-1)^{|V|}M_V(h^\pi)=-Z(G)=-(-2)^t=2^t$. Each edge of $p^\pi$ and every short rooted edge in \eqref{eq:witness} misses part of $V$. Omitting the full edge therefore breaks \eqref{eq:sign}. With those other terms fixed, its coefficient must be at least $2^t$ on this subsequence. This necessity concerns this construction only.

\subsection{Comparison with coverage testing}
Fix a root $0$ and regard a profile only on shores $A\subseteq J\sm\{0\}$. An edge containing $0$ gives the coverage atom $\ind_{\{A\cap W\ne\varnothing\}}$ for $W=T\sm\{0\}$. A general edge avoiding $0$ instead gives
\[
           \ind_{\{A\cap T\ne\varnothing\}}-\ind_{\{T\subseteq A\}}.
\]
Thus nonnegative rooted coverage is a subcone. The inclusion is strict as soon as there are two nonroot sites, since a two-site edge avoiding $0$ is not monotone on these shores. A negative rooted coefficient is therefore insufficient to prove global nonmembership.
For $\varnothing\ne T\subseteq J\sm\{0\}$ the rooted coefficient is $W_T(f)=-\Delta_T f(\{0\})$ by evaluation on the rooted basis \cite[Lemma~4.1]{yam}, as in the coverage transform \cite{ch}. For even $|T|$ it is nonnegative throughout the cone by \eqref{base}. It defines a facet since it vanishes on all but one rooted basis vector.

\textbf{A coverage example.} On $d$ nonroot sites take the weight pattern of Chakrabarty and Huang \cite[\S3]{ch}. Fix $1\le k<d$. Give weight $N=(2^d)!+1$ to every nonempty support of size at most $k$ and $-1$ to larger supports. Let $f$ be its symmetric rooted lift. On at most $k+1$ blocks, each nonempty set of nonroot blocks has a lift using one site per chosen block, of size at most $k$. Its weight covers all negative weights mapping to that set, since there are fewer than $2^d$ of them. Supports collapsing to the root contribute zero. Hence $f^\pi\in\HC(\pi)$ whenever $|\pi|\le k+1$. The relaxation meant below consists of these quotient tests together with all empty signs.

Let $\sigma$ be the sum of positive weights and $\rho$ the number of negative weights. Adding $2\rho\chi_J$ gives $f'$ satisfying all empty signs by \eqref{eq:mob} and odd full-set cancellation. Yet $W_T(f')=-1$ whenever $k<|T|<d$ is even. Thus whenever such an even size exists, $f'$ is separated from the cone. Every split costs at least $f'(\{0\})=\sigma+\rho$, and the displayed signed expansion costs at most $\sigma+2\rho$. Thus the relaxed-to-exact ratio tends to one as $d$ grows, since $\sigma\ge dN$ and $\rho<2^d$. This argument alone gives no exponential cost gap.

\textbf{All proper quotients.} For even $n=|J|\ge6$ take $v\ne0$, $S=J\sm\{v\}$, $s=|S|$, $T=S\sm\{0\}$ and
\[
 f=3\chi_J-3\chi_S+\chi_T+3\sum_{i\in T}\chi_{S\sm\{i\}} .
\]
Then $W_T(f)=-3+2=-1$. If $v$ is merged, $J$ and $S$ have the same image. Otherwise a merged pair in $S$ allows deletion of a member in $T$ without changing the image of $S$. Thus all proper quotients admit integral realizations. On the discrete partition the negative term threatens only proper nonempty subsets of $S$ since $s$ is odd, and $3\chi_J$ covers these signs.

A multiple is binary. The rank-two uniform matroid on $S$ with loop $v$ has connectivity $\lambda=\sum_{i\in S}\chi_{S\sm\{i\}}-(s-2)\chi_S$ by counting split edges for shore sizes $0,1,2,\ldots,s$ in $S$. Hence
$f=\lambda+(s-5)\chi_S+3\chi_J+2\sum_{i\in T}\chi_{S\sm\{i\}}$.
Choose $s$ distinct projective directions over $\mathbb F_{2^p}$ with $2^p+1\ge s$, and a zero column at $v$. Binary expansion multiplies all projection ranks by $p$. Adding the scaled repetition terms gives $pf$.

\subsection{Why exact recovery is target specific}
Even untruncated differences together with four-block tests need not characterize the cone. On five sites take Yamaguchi's example \cite[Remark 2]{yam}. In the even basis take coefficient $-1$ at the pair $uv$, zero at all other pairs, and coefficient two on four-sets containing $uv$ and one on the remaining four-sets. The inequality $2a_{uv}+b_u\ge0$ of \cite[eq.~(2.4)]{bar}, where $b_u$ is the coefficient omitting $u$, fails.

To check second differences only $uv$ needs attention. Of the three remaining sites at least two lie on one fixed shore, so a four-edge of weight two contributes at most $-2$. Fourth differences have the required sign from the four-edges alone. Telescoping gives the same on quotients. For an odd set of blocks $X$, the function $B\mapsto\Delta_X f^\pi(B)$ decreases under inclusion by the next even order and takes opposite values at complementary bases within $\pi\sm X$ by symmetry. Thus the empty value is nonnegative. Lemma~\ref{four} now applies.
\section{Eleven sites and the block threshold}
\begin{prop}[Computer-assisted]\label{prop:finite}
For $m=5$ the exact values are
\[
 \boxed{\quad\beta_{4,4}(q_5)=\beta_{6,2}(q_5)=13,\qquad
 \beta_{7,2}(q_5)=16=\rep(q_5).\quad}
\]
In particular $K^*(5)=7$.
\end{prop}
We give rational certificates. The only extensive enumeration concerns feasibility at six blocks. The two lower bounds can be checked by short finite sums.

\textbf{Coordinates.} Average the two profiles over permutations of pairs and swaps within pairs. This preserves $q_5$, all tests, and the central singleton. The maximum singleton load cannot increase. On the shore containing $0$, let $s$ count split pairs and $t$ count pairs wholly present. A symmetric averaged profile has twenty free coordinates since $(0,5)$ is fixed to zero. Write $q(s,t)=s+\ind_{\{s+t<5\}}$.

\textbf{Upper certificate.} Take $y=x-q_5$ with the following numerators for $21x$.
\begin{center}
\begin{tabular}{c|rrrrrr}
\toprule
$t\backslash s$&0&1&2&3&4&5\\\midrule
0&273&409&488&529&551&552\\
1&391&468&509&531&530&\\
2&433&474&494&487&&\\
3&409&423&404&&&\\
4&301&262&&&&\\
5&0&&&&&\\\bottomrule
\end{tabular}
\end{center}
Thus the central load is $273/21=13$ and each endpoint has load $262/21$. A six-block partition gives a multiset of five unordered pairs of labels from $0,\ldots,5$, allowing loops, with central label zero and all nonzero labels covered. There are $12\,594$ such multisets. Up to permutations fixing zero there are $241$ representatives. The file \texttt{upper.json} stores the twenty free entries as reduced rationals, omitting the fixed zero. It gives rational nonnegative realizations on all representatives for both profiles. The verifier checks the $64$ shores of every realization and verifies coverage by relabelling. Coarser partitions inherit realizations by contraction.

\subsection{Sign enumeration and exact lower certificates}
Enumerating the $678\,570$ partitions by restricted growth strings, the verifier checks all $66\,298\,808$ nonempty coefficients in \eqref{eq:sign} in total over the two profiles. None violates the required sign. Submodularity follows from four-block membership. This proves $\beta_{6,2}\le13$ and, by the merging argument in Proposition~\ref{budget}, $\beta_{4,4}\le\beta_{6,2}$ on this target.

For a word $u$ on the ordered sites $0,a_1,b_1,\ldots,a_5,b_5$, let digit $i$ denote a variable block, letter B the fixed base, and a dot (\texttt{.}) the remaining sites. The first character of every word below is the digit $0$, so the centre always lies in a variable block. Define
\[
 D_u(f)=-\sum_{S\subseteq\{\text{digits of }u\}}(-1)^{|S|}
 f(\{\text{sites bearing B or a digit in }S\}).
\]
Without B this is an empty sign. With B the orders below are two or four. At $(4,4)$ these are explicit tests. At $(7,2)$ the fourth orders follow by merging the fixed shores into at most two blocks (Proposition~\ref{budget}). Empty signs apply at every block count. The two groups of columns below specify separate sums $A$ and $B'$ of the indicated multiples of $D_u(f)$.
\begin{center}\small
\begin{tabular}{ccc@{\qquad}ccc}
\toprule
\multicolumn{3}{c}{$A$}&\multicolumn{3}{c}{$B'$}\\
$f$&word&weight&$f$&word&weight\\\midrule
x & \texttt{0.....BB123} & $7/2$ & x & \texttt{0.B.B.B1123} & $240$\\
y & \texttt{0...BB1B2B3} & $6$ & y & \texttt{01122334567} & $11$\\
y & \texttt{0..B1B1B2B3} & $1$ & y & \texttt{0.1.2334455} & $6$\\
x & \texttt{0.B.B.B1123} & $13/4$ & y & \texttt{0.1.2.34567} & $20$\\
y & \texttt{0.B.1.1.2.3} & $1$ & y & \texttt{0....B1B2B3} & $240$\\
y & \texttt{0.B.B.B.B11} & $5/2$ &  & & \\
x & \texttt{0.111232425} & $1/2$ &  & & \\
x & \texttt{01122343545} & $1/4$ &  & & \\
\bottomrule
\end{tabular}
\end{center}
Substitution of $y=x-q_5$ gives $A=x(\{0\})-13$. This proves the first equality. To make both coefficient checks explicit, associate each evaluation with the unit vector for its type $(s,t)$, using zero for $(0,5)$. For a term applied to $y$ subtract $q(s,t)$ as its constant. Sum these vectors and constants with the displayed signs and weights. For $A$ this gives one unit at $(0,0)$ and constant $-13$. The file \texttt{lower.json} records the corresponding singleton multipliers, $1$ at the centre and $0$ at an endpoint.

\textbf{Seven blocks.} For a digit-only quotient word $u$ on labels $0,\ldots,6$, set
\[
 Q_{u,w}(f)=\sum_{j=1}^{63}w_j f^\pi(S_j),
\]
where $\ell\in S_j$ iff bit $\ell$ of $j$ is set (bit 0 is least significant, label 6 is omitted). The two quotient rows of \texttt{seven.json} give integer vectors $w^y,w^x$ in this order. The same bit convention applies to support masks in \texttt{upper.json}.

\subsection{Why the seventh block matters}
For each of the two integer vectors, check
\[
 \sum_{j=1}^{63}w_j\ind_{\{0<|S_j\cap E|<|E|\}}\ge0
 \qquad(E\subseteq\{0,\ldots,6\},\ |E|\ge2).
\]
These $120$ checks per vector certify validity of $Q$ by linearity. With the words
$u_y=\texttt{01234454634}$ and $u_x=\texttt{01234442526}$,
the same type-coordinate summation as above gives
\[
 B'+Q_{u_y,w^y}(y)+Q_{u_x,w^x}(x)=48x(\{0\})-768 .
\]
The certificate therefore gives $x(\{0\})\ge16$ at seven blocks. The split in \eqref{eq:primal} supplies equality. Monotonicity in $K$ proves the assertion about $K^*(5)$. \hfill$\square$

\textbf{Interpretation.} At $K=7$, grouping the two fixed shores guarantees arbitrary-base tests up to even order four. The calculation shows exactly what is missed by retaining only those tests, all empty signs and four-block membership. Together they permit cost $13$, whereas the full seven-block cone forces $16$. This does not classify the facets of that cone.

\textbf{A compact specification of the two vectors.}
In the table below each string starts at the stated index $j$. The symbols $+$ and $-$ denote $240$ and $-240$ respectively. All unspecified entries vanish.
\begin{center}
\begin{tabular}{crl}
\toprule
Vector & Start & Entries\\\midrule
$w^y$ & 8 & \texttt{{-}++{-}+{-}{-}+}\\
$w^y$ & 18 & \texttt{{-}+{-}++{-}}\\
$w^y$ & 40 & \texttt{+{-}{-}+{-}+}\\
$w^y$ & 48 & \texttt{{-}++{-}+{-}{-}+}\\
$w^x$ & 8 & \texttt{{-}++{-}+{-}{-}+}\\
$w^x$ & 20 & \texttt{{-}++{-}+{-}{-}+}\\
$w^x$ & 40 & \texttt{+{-}{-}+{-}++{-}}\\
$w^x$ & 52 & \texttt{+{-}{-}+{-}++{-}}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A distributional qualification}
Set $\widetilde q_m=p+\chi_J$, of maximum positive load two. On the shore away from $0$, the error is one precisely on nonempty subsets containing no full pair. Each pair allows three such local choices. For a uniformly random shore $A\subseteq R$,
\begin{equation}\label{eq:error}
 \mathbb E\big[(q_m(A)-\widetilde q_m(A))^2\big]=(3^m-1)/4^m.
\end{equation}
The maximum error remains one. This is a statement about uniformly weighted cuts, not an approximation guarantee for a tensor in Frobenius norm or for an arbitrary distribution of geometric cuts.

\section{Discussion}
For a normalized symmetric profile $f$ and a placement $z\in(\RR^d)^J$, define
\[
 H_f(z)=\frac{\sqrt{2\pi}}{2}\mathbb E_{g\sim N(0,I_d)}
 \int_\RR f(\{i:\langle g,z_i\rangle>u\})\,du .
\]
For code profiles this is motivated by the Gaussian cut formula in \cite[Theorem A.1 and (A.7)]{atg}. For the two-point argument see also \cite[Appendix F.1]{diao}. Place $S$ at a unit vector and its complement at zero. The integral is distributed as $|g_1|f(S)$, so $H_f(z)=f(S)$. Equality at every placement in any fixed dimension $d\ge1$ therefore recovers every cut. This transfers the exact load statement to identities of these price functions. This concerns exact cut identities. Diao \cite[Appendix F.3]{diao} studies sums of tensor restrictions on five parties.

Two questions remain. For which block counts is the relaxed cost comparable to the true cost? What happens if realizations on different quotients must agree, after projection, on the weights of common coarsenings? Equation~\eqref{eq:error} also suggests specifying a distribution before asking for approximate representation costs.

For scalar placements $u$, the price is the Lov\'asz extension \cite{lov}. Write $\underline u_i=\min(u_{a_i},u_{b_i})$ and $\overline u_i=\max(u_{a_i},u_{b_i})$. Integrating \eqref{eq:q} gives
\[
 H_{q_m}(u)=\sum_i |u_{a_i}-u_{b_i}|+
 (\max_i \underline u_i-u_0)_++(u_0-\min_i \overline u_i)_+.
\]
Indeed each split contributes an interval length. Above the central level a complete pair exists up to $\max_i \underline u_i$, and below it a complete pair on the opposite shore exists down to $\min_i \overline u_i$. The Gaussian normalization cancels the mean absolute scalar. Binary maxima via $a+(b-a)_+$ and balanced trees give an affine/ReLU circuit of linear size and logarithmic depth. Thus exponential signed load can coexist with a small circuit. Training and generalization require separate analysis.
\section*{Reproducibility and disclosure}

The general results have analytic proofs. For Proposition~\ref{prop:finite}, the supplement (\href{https://doi.org/10.5281/zenodo.25451825}{doi:10.5281/zenodo.25451825}) provides rational certificates and integer or rational checks. Run \texttt{sh run.sh} with Python 3.10+ and GNU C++17 and compare with \texttt{expected.txt}. No LP solver is required.
 
\textbf{Use of AI.}
The author worked jointly with ChatGPT (OpenAI) and Claude (Anthropic) on the mathematics, writing, software and internal verification. The author is responsible for the manuscript. These checks are internal and do not constitute external peer review.

\textbf{Licence.} This preprint is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).
\end{document}